\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{133D58}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Christopher D. Long},pdftitle={A characterization of pushdown Bernoulli factories}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}

\newcommand{\A}{\mathbb A}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\rad}{\rho}
\newcommand{\B}{\mathcal B}
\title{\textcolor{ink}{A characterization of pushdown Bernoulli factories}}
\author{Christopher D. Long}
\date{11 December 2026}
\allowdisplaybreaks
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
For an unknown coin bias in the open unit interval, we characterize functions simulated by almost surely terminating pushdown automata. The nontrivial functions are precisely the real analytic branches of algebraic functions over the rationals with values strictly between zero and one. In particular, every positive integral root of the input bias is realizable, while the minimum of the two face probabilities is impossible. The necessity argument uses the row sums of the return probabilities to remove critical directions from the Jacobian. The converse combines a mutually recursive root construction, a change of parameter and polynomial approximation near a simple algebraic branch. The resulting machines have exponentially decaying running-time tails on every compact subinterval.
\end{abstract}

\section{Statement and model}

Mossel and Peres \cite[Theorem 1.2 and Section 3]{MP} proved that a pushdown simulation produces an algebraic function. Their Problem~4.2 asks whether algebraicity suffices. We identify the missing condition and prove that it suffices together with algebraicity. Occil \cite{Occil,SE} highlighted the minimum function and roots of odd prime order as test cases.

Mossel and Peres constructed a stack machine for the square root. Mendo \cite{Mendo} gives power-series simulations for fractional powers in the unrestricted model. Here the construction for every root order uses a finite control and one stack, with a uniform exponential moment on each compact interior interval.

We use the open interval in \cite[Definition 1.5 and Section 3]{MP} and \cite{Occil}. The machine has finitely many states, a finite stack alphabet and a fixed nonempty initial stack. At each step an independent toss with success probability $p$ determines, together with the state and top symbol, the new state and a word replacing that symbol. At the first empty stack the state specifies the output bit. All machines considered here halt almost surely for every $0<p<1$. The transition table is independent of $p$.

\begin{theorem}\label{main}
For $f:(0,1)\to(0,1)$, the following conditions are equivalent.
\begin{enumerate}
\item A pushdown machine simulates a bit of bias $f(p)$.
\item The function $f$ is real analytic on $(0,1)$ and there is a nonzero $P\in\Q[t,y]$ with $P(p,f(p))=0$ throughout $(0,1)$.
\item A single pushdown machine simulates $f$ with the following property. For each compact $I\subset (0,1)$ there is $s>1$ such that its toss count $T$ satisfies $\sup_{p\in I}\E_p s^T<\infty$.
\end{enumerate}
The only further achievable functions with values in $[0,1]$ are the constants zero and one.
\end{theorem}

Indeed, a finite path of positive probability for one interior bias has positive probability for every interior bias. This gives the last assertion. The theorem excludes $\min(p,1-p)$, which obeys $(y-p)(y-1+p)=0$ and has a corner at $1/2$. Even an irreducible equation can fail the test. An example is the real cube-root branch $1/2+\sqrt[3]{p-1/2}/4$, which has a vertical tangent at $1/2$. The roots $p^{1/k}$ are analytic at every interior point for all integers $k\ge 1$. We give explicit machines for them in Section~\ref{roots}.

\section{Analyticity of the return probabilities}

We prove the additional regularity in condition 2. Algebraicity follows from \cite{MP}. The argument allows machines with infinite expected running time. We can assume that each step replaces the top symbol by at most two symbols and that the initial stack is a single symbol. Longer bounded words can be generated in reverse push order using auxiliary states and a temporary symbol. Deterministic steps simply ignore the coin.

A \emph{row} $r$ specifies a reachable pair of state and top symbol. Its return is the first exposure of the stack below that symbol. Each reachable row returns almost surely because reaching it has positive probability and a failure to return prevents the machine from halting. The return law is independent of the suffix below the symbol. Keep exactly the return states $j$ reached along some finite return path and denote this set by $J_r$. Both reachability and these finite sets are independent of $p\in(0,1)$. Put
\[
 x_{rj}=\PP_p(\text{row }r\text{ returns in state }j),\qquad
 (Su)_r=\sum_{j\in J_r}u_{rj}.
\]
Thus $x>0$ and $Sx=\one$. Each entry of $x$ is lower semicontinuous in $p$ by truncation to finite times. The fixed row sums imply upper semicontinuity as well.

In particular $x$ is continuous on the open interval, with no moment assumption.

The first step gives a polynomial map $F=F_p$ with $x=F(x)$. Suppress the positive weight $p$ or $1-p$ of each possible step. A direct return contributes a unit vector, a single call copies a row $u_s$, and two successive calls contribute
\begin{equation}\label{double}
 F_{rj}\ \text{receives}\quad
 \sum_{k\in J_s}u_{sk}\,u_{a(k),j}.
\end{equation}
Here $a(k)$ is the row of the second symbol after the first returns in state $k$. Missing entries are zero. Every feasible output of $a(k)$ occurs in $J_r$ by concatenation of paths. In particular, all the displayed products with feasible indices occur. Iteration from zero counts finite return trees of bounded height, hence increases to $x$. This proves that $x$ is the least nonnegative fixed point. For the general framework of return equations for recursive Markov chains, see Etessami and Yannakakis \cite{EY}.

One can also recover algebraicity directly. The statement that $u$ is a nonnegative fixed point below every other nonnegative fixed point is a first-order formula over the reals with rational coefficients in $(p,u)$. Quantifier elimination for real closed fields makes the graph of each coordinate, and of the output sum, semialgebraic over $\Q$. For a graph in the plane take a finite sign decomposition using nonzero polynomials. Any realized sign pattern without an equality would contain an open set, impossible for a graph. Thus the product of the finitely many defining polynomials vanishes on the graph.

Write $A=DF_p(x)$. We have
\begin{equation}\label{intertwine}
 A\ge 0,\qquad \rad(A)\le 1,\qquad SA=MS
\end{equation}
for a nonnegative matrix $M$ on the rows. To see the spectral inequality, suppose $Av=\rad(A)v$ with $v\ge 0$, $v\ne0$ and $\rad(A)>1$, using Perron--Frobenius. Then
\[
 F(x-\epsilon v)=x-\epsilon\rad(A)v+\epsilon^2 F^{[2]}(v),
\]
where the last polynomial is the quadratic part. If $v_i=0$, then $(Av)_i=0$ and $x>0$ force $F_i^{[2]}(v)=0$ by nonnegativity. For sufficiently small $\epsilon>0$ this gives $0\le F(x-\epsilon v)\le x-\epsilon v$, contradicting iteration from zero. For the last equality of \eqref{intertwine}, sum \eqref{double} over return states and differentiate at $x$. The resulting expression on a variation $u$ is
\[
 (Su)_s+\sum_{k\in J_s}x_{sk}(Su)_{a(k)}.
\]
Single calls and direct returns give the other contributions. Since $S$ is onto, $M$ is the induced map on the quotient by $\ker S$ and $\rad(M)\le1$.

\begin{lemma}\label{tangent}
The restriction of $I-A$ to $\ker S$ is invertible.
\end{lemma}

\begin{proof}
Decompose $M$ into strongly connected components of its directed graph. Use the edge convention $j\to i$ for a positive entry in row $i$, column $j$. The corresponding groups of coordinates of $A$ give a compatible block triangular decomposition by \eqref{intertwine} and nonnegativity. For a row component $B$, write $M_B,A_B$ for the diagonal blocks and $S_B$ for row summation on this group. Then $S_B A_B=M_B S_B$. Each diagonal block of the restriction to $\ker S$ is the restriction to $\ker S_B$.

Take a positive left Perron vector $w$ of the irreducible $M_B$ (a singleton zero block is immediate). The vector $w^\top S_B$ is strictly positive and is a left eigenvector of $A_B$ with eigenvalue $\rad(M_B)$. Consequently $\rad(A_B)=\rad(M_B)$. Only the case $\rad(M_B)=1$ needs further work.

Call a strongly connected component $D$ of $A_B$ critical if its diagonal block has radius one. Embed its positive right Perron vector into the coordinates of $A_B$, extending by zero to obtain $v$. Since $A_Bv\ge v$ and $w^\top S_B A_Bv=w^\top S_Bv$, equality holds in every coordinate. Thus no edge from $D$ leads outside $D$ within $A_B$. Moreover $S_Bv$ is a nonzero nonnegative fixed vector of the irreducible $M_B$. It is strictly positive. Thus $D$ meets every row of $B$.

Some monomial of an equation in $D$ must contain two factors from $D$. Otherwise, at the fixed values of the outside variables, the equations in $D$ would be $x_D=A_{DD} x_D+c$ with $c\ge0$. A positive left Perron vector forces $c=0$. Strict positivity of the outside variables then shows that every monomial in these equations requires an input in $D$. Iteration from zero would leave that entire component zero, a contradiction.

Choose such a quadratic term, say $u_{sk}u_{a(k),j}$ in an equation with row $r\in B$. Suppose there is a second critical component $D'$. It meets the row $a(k)$, so some $(a(k),j')$ belongs to $D'$. The same transition in \eqref{double} contributes $u_{sk}u_{a(k),j'}$ in the equation with coordinate $(r,j')$. Both factors are positive at $x$, so this gives edges from $D$ and $D'$ to the same vertex of $A_B$. The destination is retained because the first and second return paths can be concatenated. Its row is $r\in B$, so both edges lie inside this diagonal block. This contradicts the absence of outgoing edges from each critical component.

There is therefore a single critical component of $A_B$. Its Perron eigenvalue is simple, and every other component has radius less than one. The eigenvalue one of $A_B$ is simple and its eigenvector has nonzero row projection. Hence the restriction to $\ker S_B$ has no eigenvalue one, as required.
\end{proof}

The affine space $Su=\one$ is invariant under $F_p$ by the row formulas, including for signed $u$. In coordinates on that space, the equation $u-F_p(u)=0$ has invertible derivative by Lemma~\ref{tangent}. The real analytic implicit function theorem and continuity identify $x(p)$ with the analytic solution locally at every $p\in(0,1)$. Summing the desired initial-row exits proves condition 2.

\section{Simulation conventions and running times}\label{conventions}

We call a routine \emph{fast} if it has the exponential moment in condition 3. Procedures below use only finite local data in addition to a stack of return instructions. A call places the callee above a continuation symbol containing the caller's finite data. On return the bit is carried in the state. Loops use a fixed instruction, and all tests can be implemented by finite control. Extra deterministic transitions consume ignored tosses. Fresh tosses after an almost surely finite stopping time are independent of the preceding run.

A fair bit is available by repeating pairs of tosses until they differ and reading the first toss. Rational choices then follow from rejection using bounded blocks of fair bits. Both procedures are fast. We use the following closure facts.
\begin{itemize}
\item Bounded sequences of fast calls are fast. A finite list of fast routines has $\sup_{p\in I}\E_p s^T\to1$ as $s\downarrow1$ on each compact interval $I$, by interpolation with a common exponential moment.
\item A fast trial repeated independently until acceptance is fast when its acceptance probability is bounded below on $I$. Indeed $\sup_{p\in I}\E_p[s^T\one_{\rm reject}]<1$ for $s>1$ sufficiently close to one. Sum the geometric series. Choosing two equiprobable labels and accepting with respective biases $U,V$ gives probability $U/(U+V)$ for the first accepted label.
\item An outer fast factory driven by a simulated coin of continuous interior bias $t(p)$ remains fast if the inner routine is fast. For a compact $I$, $t(I)$ lies in a compact interior interval. Conditional on either output, the inner routine's exponential moment tends uniformly to one as $s\downarrow1$, since both output probabilities are bounded below on $I$. Conditional on each finite outer path, multiply these bounds and a bounded overhead per step. Then apply the outer exponential moment.
\end{itemize}
The unweighted closure under composition and Bernstein choices is also discussed in \cite{Supp}. A finite list of strictly positive rational functions in $p$ with rational coefficients summing to one can be sampled in finite control. Choose the labels in succession using their conditional probabilities. Each nonfinal probability is an interior rational function, so the finite-automaton theorem of Mossel and Peres \cite{MP} applies. Such a finite automaton is fast. From each reachable nonterminal state there is a finite path to termination, with lengths uniformly bounded over this finite list of states and probabilities uniformly positive on a compact interval. This gives a geometric tail in blocks.

\section{Every positive integral root}\label{roots}

\begin{proposition}\label{root}
For every integer $k\ge 1$, there is a fast pushdown simulation of $p^{1/k}$.
\end{proposition}
\begin{proof}
The case $k=1$ is immediate. For $k\ge2$, use types $i\in\{0,\ldots,k-1\}$ with successor $j=j(i)=2i\bmod k$. Set
\[
 c=\tfrac18,\qquad r_i=1+i/k,\qquad X_i=c p^{r_i},
 \qquad t_i=c p^{2r_i-r_j}.
\]
The exponent in $t_i$ is either one or two, and $X_i^2=t_i X_j$. Define
\[
 b=cp^2/4,\qquad e_i=b(t_i-b),\qquad w=(2+2b)^{-1}.
\]
A type $i$ procedure chooses one of four branches.
\begin{center}
\begin{tabular}{ll}
\hline
Probability & Action \\ \hline
$w$ & Call type $i$. On success return one. Otherwise call type $i$ again \\
    & and return its bit.\\
$w t_i$ & Call type $j$ and return its bit.\\
$w e_i$ & Return one.\\
$1-w(1+t_i+e_i)$ & Return zero.\\ \hline
\end{tabular}
\end{center}
The probabilities are positive rational functions and the last exceeds $b$, since $w\le1/2$, $t_i\le1/8$, $b\le 1/32$ and $e_i\le1/256$. Only a continuation specifying $i$ and the instruction to test the first bit is needed in the first branch. If the bit is one, that continuation pops immediately and returns one. If it is zero, the continuation is replaced by a fresh type $i$ call. In particular the second call is made only after a zero.

Let $u_i,v_i$ denote the probabilities of returning one and zero, allowing for possible nontermination. The first-step equations are
\begin{align*}
 u_i &= w(u_i+v_i u_i+t_i u_j+e_i),\\
 v_i &= w(v_i^2+t_i v_j)+1-w(1+t_i+e_i).
\end{align*}
Set $d_i=X_i-b\in(0,1)$. The identity $X_i^2=t_i X_j$ gives
\[
 d_i^2=-2b d_i+t_i d_j+e_i.
\]
Hence $(d_i,1-d_i)_i$ is a stochastic fixed point. Finite-tree iteration gives $u_i\le d_i$ and $v_i\le1-d_i$. For $z_i=1-u_i-v_i$, summation of the equations gives
\[
 z_i=w(1+v_i)z_i+w t_i z_j
 \le w(2-d_i)z_i+w t_i z_j=:(Lz)_i.
\]
This nonnegative linear map satisfies $LX<X$ because
\[
 (1-w(2-d_i))X_i=w(X_i+b)X_i>w t_i X_j.
\]
Taking the maximum of $z_i/X_i$ gives $z=0$. Thus the claimed success probabilities $d_i$ are exact.

To obtain an $X_i$ coin, move probability $b$ from the direct zero branch to the direct one branch \emph{only in the initial choice}. All recursive calls still use the original table. Write $a=cp$ and $u=p^{1/k}$, so $X_1=a u$. In each trial choose a uniform label from $0,\ldots,k$. For label zero, accept with probability $a^k(1-p)$ and output zero on acceptance. For label $h\ge1$, accept with probability $a^{k-h}X_1^h$ and output one on acceptance. These products use independent calls. Repeat on rejection. The odds of a one are
\[
 \frac{u+\cdots+u^k}{1-p}=\frac{u}{1-u},
\]
as required.

It remains to bound running times in the recursive table. Write $G$ for the first-step map in $(u,v)$ and $J$ for its derivative at the stochastic solution. For pairwise summation $S$ one has $SJ=LS$, directly from the equations. In fact, using $t_i X_j=X_i^2$ and $d_i=X_i-b$, one has
\[
 (LX)_i=w(2-d_i)X_i+w t_i X_j=w(2+b)X_i=(1-wb)X_i .
\]
This also holds for coincident child types, with their derivative contributions added. Since $LX<X$, the norm $\|h\|=\max_i (S|h|)_i/X_i$ makes $J$ a strict contraction by nonnegativity. Thus $I-J$ is invertible.

Charge a fixed integer $C$ per invocation in addition to the toss cost $D$ of selecting its local branch, with $C$ an upper bound on all local bookkeeping along any child outcomes. This charge includes ignored tosses and avoids any dependence of the charged overhead on a child's returned bit. In $G$ replace each branch probability by $\E_p[s^{D+C}\one_{\{\text{branch}\}}]$. The resulting map $G_{p,s}$ computes the recursion for the two generating functions with this dominating charge. The charged time bounds the actual toss count from above. The weighted coefficients are analytic near each $(p,1)$ because the finite-state choice has a transient nonterminal transition matrix at each interior $p$. Explicitly its generating functions are entries of a finite matrix resolvent times exit weights. At $s=1$ the map reduces to $G$. The implicit function theorem gives a positive finite fixed point near each $(p,1)$. For real $s>1$ sufficiently close to one, finite-tree iteration is bounded by this point, proving a locally uniform exponential moment. A finite subcover gives one on each compact interval. The final acceptance probability is positive and continuous there, so the closure facts complete the proof.
\end{proof}

\paragraph{Coefficient exponents.}
Complementing both the input and the output of the cube-root machine gives a pushdown simulation of $g(p)=1-(1-p)^{1/3}$. The binomial expansion and Stirling's formula give
\[
 [p^n]g(p)=\frac{\Gamma(n-1/3)}{3\Gamma(2/3)\Gamma(n+1)}
 \sim\frac{n^{-4/3}}{3\Gamma(2/3)}\qquad(n\ge1).
\]
Thus even for a nonnegative Taylor series, the exponent of coefficient decay can lie outside the proposed list in \cite{Occil}.

\section{Realizing a regular algebraic branch}

Let $\A$ be the field of real algebraic numbers. For a polynomial $V$ of degree at most $n$ in $z$, write its degree-$n$ Bernstein form as
\[
 V(z)=\sum_{h=0}^n V_h\B_{h,n}(z),\qquad
 \B_{h,n}(z)=\binom{n}{h}z^h(1-z)^{n-h}.
\]
If each $V_h$ is a realizable bias, count the successes in $n$ independent $z$ tosses and use the corresponding bias. We will use two elementary facts.
\begin{enumerate}
\item For fixed degree $d$, $\max_h |V_h|\le C_d\max_{[0,1]} |V|$ by norm equivalence in finite dimension.
\item If a fixed polynomial $V(t)$ takes values strictly between zero and one on $[0,1]$, all its degree-$n$ Bernstein coefficients belong to $(0,1)$ for all large $n$. Indeed the coefficient of $t^m$ at index $h$ in degree $n\ge m$ is $(h)_m/(n)_m$ with falling factorials. This differs from $(h/n)^m$ by $O_m(1/n)$ uniformly in $h$. Thus the coefficients of $V$ approach $V(h/n)$ uniformly. The coefficients stay in the field generated by the original coefficients.
\end{enumerate}

\begin{lemma}\label{encoding}
Let $Y$ be real analytic on a neighborhood of $[0,1]$ and satisfy $R(t,Y(t))=0$ for $R\in\A[t,y]$ with $R_y(t,Y(t))\ne0$ on $[0,1]$. For all sufficiently small positive rational $\delta$, there is a rational-coefficient polynomial $g$ with $\|g-Y\|_\infty<\delta^2$ such that
\[
 z_*(t)=\tfrac12+(Y(t)-g(t))/\delta
\]
has a fast recursive simulation from the $t$ coin and finitely many algebraic constant coins in $(0,1)$, assuming these constants are available by fast routines. If $R\in\Q[y]$ and $Y$ is constant, this construction needs only rational constant coins.
\end{lemma}

\begin{proof}
Set $d=\deg_y R\ge1$. Choose a polynomial $Q$ with rational coefficients approximating $1/R_y(t,Y(t))$ uniformly, to a tolerance specified below. For each small $\delta$, choose $g$ as above. These choices are possible by polynomial approximation and density of rational coefficients. In the constant case take $Q$ and $g$ constant rational. Define
\[
 G(t,z)=z-\frac{Q(t)}{\delta}R\bigl(t,g(t)+\delta(z-1/2)\bigr).
\]
It has fixed point $z_*(t)$ in the second variable. This point lies in $(0,1)$ and is within $\delta$ of $1/2$. Taylor expansion about $Y$ gives, uniformly on the unit square,
\[
 G(t,z)-\tfrac12
 =\bigl(1-Q(t)R_y(t,Y(t))\bigr)(z-1/2)+O(\delta).
\]
The error estimate holds for fixed $Q$ independently of the degree of $g$ since only its uniform approximation error is used. Choose $Q$ and then $\delta$ so that the supremum is below $1/(8dC_d)$. The degree in $z$ is at most $d$, so all degree-$d$ Bernstein coefficients in $z$ of $G$ lie within $1/(8d)$ of $1/2$, for every $t$.

Put $\eta=1/(2d)$ and write $G=(1-\eta)/2+\eta K$. Each degree-$d$ Bernstein coefficient of $K$ in $z$ is a polynomial of $t$ taking values in $[1/4,3/4]$. After elevating the degree in $t$ to a common $n$, we obtain
\[
 K(t,z)=\sum_{h=0}^d\sum_{a=0}^n c_{ha}\B_{h,d}(z)\B_{a,n}(t),
 \qquad c_{ha}\in\A\cap(0,1).
\]
In the constant rational-equation case we can take $n=0$ and all $c_{h0}$ rational.

With probability $1-\eta$ return a fair bit. Otherwise make $d$ independent recursive calls and $n$ fresh $t$ tosses, count the successes $h,a$ and return a bit with bias $c_{ha}$. The call tree is a branching process with mean offspring $\eta d=1/2$. It is finite almost surely, since the expected size of generation $m$ is $2^{-m}$. Its total size has an exponential moment. Indeed the equation for its generating function $U=s(1-\eta+\eta U^d)$ has a finite positive solution near $(s,U)=(1,1)$ by the implicit function theorem, and iteration from zero bounds the truncated tree sums. Conditional on each finite tree, the exponential moments of local costs are bounded by factors tending uniformly to one as $s\downarrow1$. For the initial rational choice at each node this holds even conditional on its branch since both probabilities are positive constants. All other local work is bounded in number of fast calls, uniformly over the child bits. More explicitly, condition on the finite tree $\tau$ of branch decisions. Give each invocation independent random tapes for the analysis, which has the same law as successive fresh tosses. Given the entire child histories, the parent cost has a conditional exponential moment at most $C_I(s)$, for a common $C_I(s)\to1$ as $s\downarrow1$. Integrating out the parent work first and proceeding down the tree gives
\[
 \E_p[s^T\mid \tau]\le C_I(s)^{|\tau|}.
\]
The exponential moment of total size proves fast simulation.

The output bias is a fixed point of $G(t,\cdot)$. Coupling the $d$ Bernoulli inputs coordinatewise shows that $|K(t,z)-K(t,z')|\le d|z-z'|$. Thus $G$ has Lipschitz constant at most $1/2$, and the output bias equals $z_*$.
\end{proof}

\begin{corollary}\label{constants}
Every real algebraic constant $\alpha\in(0,1)$ has a fast pushdown simulation.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{encoding} to a rational minimal polynomial of $\alpha$ with $Y=\alpha$. Its derivative at $\alpha$ is nonzero in characteristic zero. The construction uses only rational choices. Given its bit $b$, output one with rational probability $g+\delta(b-1/2)$. The two probabilities are interior for sufficiently small $\delta$ and their average under the simulated bit is $\alpha$.
\end{proof}

\begin{proposition}\label{compact}
Suppose $H$ is real analytic on a neighborhood of $[0,1]$, algebraic over $\Q(t)$ and $0<H<1$ on $[0,1]$. Then $H(t)$ can be simulated by a fast pushdown machine for $0<t<1$.
\end{proposition}
\begin{proof}
First arrange an equation with nonvanishing derivative along the chosen branch. Choose a polynomial $P\in\Q[t,y]$ obtained by clearing denominators of a minimal polynomial over $\Q(t)$. Its resultant with $P_y$ in $y$ is a nonzero polynomial. Thus the zeros $t_i$ of $P_y(t,H(t))$ in $[0,1]$ are finitely many algebraic points. Write $\ell_i$ for their orders. The Taylor coefficients of $H$ at $t_i$ are real algebraic by Newton--Puiseux \cite{NP}, applied after the algebraic translation. Put
\[
 D(t)=\prod_i(t-t_i)^{\ell_i},\qquad
 q(t)=\prod_i(t-t_i)^{\ell_i+1}.
\]
Hermite interpolation gives $h\in\A[t]$ matching $H$ at every $t_i$ through order $\ell_i$. With no zeros take $D=q=1$ and $h=0$. Define
\[
 Y=\frac{H-h}{q},\qquad
 R(t,y)=\frac{P(t,h(t)+q(t)y)}{q(t)D(t)}.
\]
The quotients defining $Y$ have removable singularities. The constant coefficient of the numerator defining $R$ vanishes at $t_i$ to order at least $2\ell_i+1$ by Taylor expansion about $H$, using $P(t,H)=0$. Its linear coefficient $q P_y(t,h)$ is divisible by $qD$ since $h-H$ vanishes to order $\ell_i+1$. All higher coefficients contain $q^2$. This proves $R\in\A[t,y]$. We have $R(t,Y)=0$ and
\[
 R_y(t,Y)=P_y(t,H)/D(t)
\]
with a nonvanishing analytic extension across all $t_i$.

Apply Lemma~\ref{encoding} and Corollary~\ref{constants} to simulate $z_*$. Given its bit $b$, use the polynomial probability
\[
 V_b(t)=h(t)+q(t)\bigl(g(t)+\delta(b-1/2)\bigr).
\]
Both $V_b$ are within $\|q\|_\infty(\delta^2+\delta/2)$ of $H$ uniformly. For sufficiently small $\delta$ they therefore lie strictly inside the unit interval on all of $[0,1]$. Degree elevation in $t$ and Corollary~\ref{constants} give fast simulations of $V_b$. Using fresh randomness for these simulations, the resulting output has probability $h+qY=H$.
\end{proof}

\section{Removing endpoint singularities}

We now prove condition 3 of Theorem~\ref{main} from condition 2. At each endpoint the bounded algebraic function $f$ has a convergent one-sided Puiseux expansion with no negative exponents, by Newton--Puiseux \cite{NP}. An analytic branch on an adjacent open interval selects one such expansion, since distinct local branches are separated sufficiently near the endpoint away from it. Choose a positive integer $m$ clearing the denominators at both endpoints. The change of variable
\[
 t=\frac{p^{1/m}}{p^{1/m}+(1-p)^{1/m}},\qquad
 p=\psi(t)=\frac{t^m}{t^m+(1-t)^m}
\]
is realizable by Proposition~\ref{root} and a two-label acceptance trial. Now $F(t)=f(\psi(t))$ extends analytically to a neighborhood of $[0,1]$. Indeed near zero $\psi$ is $t^m$ times a positive analytic unit, and near one $1-\psi$ is $(1-t)^m$ times such a unit.

Let $a,b\in\mathbb Z$ be the orders of $F/(1-F)$ at zero and one, with negative order for a pole. Then
\[
 W(t)=t^{-a}(1-t)^{-b}\frac{F(t)}{1-F(t)},\qquad
 H(t)=\frac{W(t)}{1+W(t)}
\]
extend analytically across the endpoints, with $W$ strictly positive and finite and $H$ strictly between zero and one throughout $[0,1]$. All are algebraic over $\Q(t)$. Proposition~\ref{compact} realizes $H$ from the $t$ coin. Write $a_+=\max(a,0)$ and $a_-=\max(-a,0)$, and likewise for $b$. Use a two-label acceptance trial with weights
\[
 U=t^{a_+}(1-t)^{b_+}H(t),\qquad
 V=t^{a_-}(1-t)^{b_-}(1-H(t)).
\]
The first label has eventual probability $U/(U+V)=F(t)$. The sum of weights is positive on the open interval and bounded below on each compact subinterval. Section~\ref{conventions} therefore gives a fast pushdown simulation of $f(p)$, completing the proof.

\paragraph{Scope.}
The parameter domain is the entire open interval. Termination at $p=0$ or $p=1$ would be an additional restriction. For example, if $f(0)=0$ and the machine halts on the all-zero input after $N$ tosses, then $f(p)\le1-(1-p)^N\le Np$. This excludes $p^{1/k}$ for $k>1$ under that endpoint convention. The compact-interval bounds concern the existence of a fast realization of each admissible function. Individual machines for the same function may have much heavier tails. The mutually recursive construction also shows why restrictions on exponents for series with nonnegative coefficients in a single parameter do not apply directly to these machines. Here the two input weights are $p$ and $1-p$.

\paragraph{Disclosure.} OpenAI ChatGPT and Codex assisted with the mathematical development, writing and review. The text is primarily AI-generated. The author has checked and understood the statements and results. Independent review of the proofs is pending.

\end{document}